\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\begin{document}
\title{Counterexamples to a conjecture on shelf polynomials}
\hypersetup{pdftitle={Counterexamples to a conjecture on shelf polynomials},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 28 December 2026}
\maketitle
\begin{abstract}
A shelf is a set with a right distributive operation. Elhamdadi, Fernando, and Goonewardena conjectured that every connected idempotent shelf has shelf polynomial $P(S)=|S|st$. We show that the conjecture is false already for a known object: the six transpositions of $S_4$ under conjugation form a connected quandle with $P=6s^2t^2$. We also construct connected idempotent shelves that are not racks with polynomial different from $|S|st$ at every order $n\ge 6$ with $n\ne 7$. The two families have orders $6+2k$ and $9+2k$ and polynomials $(4+2k)st+2s^2t^2$ and $(6+2k)st+2s^2t^3+s^3t$. The main theorem is formalized in Lean~4. Two SAT solvers found no counterexample at order $7$; that computation is not formalized.
\end{abstract}

\section{Introduction: definitions and the conjecture}
A \emph{shelf} $(S,*)$ is a set $S$ with a binary operation $*$ that is right distributive: for all $x,y,z\in S$,
\[(x*y)*z=(x*z)*(y*z). \tag{RD}\]
The right translation by $a$ is $R_a(x)=x*a$. The shelf is \emph{connected} if the monoid generated by the $R_a$ acts transitively on $S$: for all $x,y\in S$ there are $a_1,\dots,a_m$ with $y=(\cdots((x*a_1)*a_2)\cdots)*a_m$. It is \emph{idempotent} if $x*x=x$ for all $x$. It is a \emph{rack} if every $R_a$ is bijective; an idempotent rack is a \emph{quandle}. It is \emph{Latin} if every row $x\mapsto (y\mapsto x*y)$ is a permutation.

For a finite shelf $S$ and $x\in S$ put
\[r(x)=|\{y\in S : x*y=x\}|,\qquad c(x)=|\{y\in S : y*x=y\}|,\]
and define the \emph{shelf polynomial}
\[P(S)=\sum_{x\in S} t^{r(x)}s^{c(x)}.\]
In a multiplication table $M[x][y]=x*y$, $r(x)$ counts the occurrences of $x$ in row $x$, and $c(x)$ counts the entries in column $x$ equal to their row index.

In Section~5 of \cite{efg} the authors state the following conjecture. We quote it exactly: ``If a connected shelf $S$ is idempotent, then $P(S)=|S|st$, where $|S|$ is the cardinality of $S$.''

The smallest counterexample is a known object, and we state it at once. Let $T$ be the set of the six transpositions of $S_4$, with operation $x*y=yxy^{-1}$ (conjugation). This is a connected quandle: it is a shelf because conjugation is an automorphism, it is idempotent because $x*x=x$, every $R_y$ is bijective, and the inner automorphism group acts transitively on transpositions. For each transposition $x$ there are exactly two transpositions $y$ with $yxy^{-1}=x$, namely $y=x$ and $y$ the disjoint transposition; hence $r(x)=2$ for all $x$, and the same count gives $c(x)=2$ for all $x$. Therefore
\[P(T)=6s^2t^2\ne 6st.\]
So the conjecture fails already for quandles at order $6$.

\begin{theorem}\label{thm:main}
For every $n\ge 6$ with $n\ne 7$ there is a connected idempotent shelf of order $n$ with $P\ne nst$. More precisely, for every $k\ge 0$ there are connected idempotent shelves $E[k]$ of order $6+2k$ with
\[P(E[k])=(4+2k)st+2s^2t^2,\]
and $S9[k]$ of order $9+2k$ with
\[P(S9[k])=(6+2k)st+2s^2t^3+s^3t.\]
\end{theorem}

Theorem~\ref{thm:main} is proved in Section~3. None of the shelves $E[k]$ and $S9[k]$ is a rack, because each contains its seed as a subshelf and the seeds have right translations that are not injective. Section~4 explains why non-racks are needed at prime orders $n\ge 11$. Section~2 gives the order-$6$ seed $E$ and the order-$9$ seed $S9$ by explicit tables. Section~5 records two positive results and unboundedness. Section~6 discusses orders $n\le 5$ and $n=7$, which are computations and not part of the Lean theorem. The final unnumbered section states exactly what is formalized in Lean.

\section{Two seed shelves}
Tables are written with $M[x][y]=x*y$; rows are indexed by $x$ and columns by $y$ in increasing order. Both tables below were checked directly from the definitions: (RD) on all triples, the diagonal, connectivity by reachability, and the counts $r$ and $c$. The same checks are repeated by the Lean formalization with \texttt{decide}.

\begin{lemma}\label{lem:E}
Let $E$ on $\{0,1,2,3,4,5\}$ have rows
\[
\begin{array}{r|rrrrrr}
* & 0&1&2&3&4&5\\ \hline
0:&0&0&3&2&5&4\\
1:&1&1&3&2&5&4\\
2:&3&3&2&0&1&5\\
3:&2&2&0&3&4&1\\
4:&5&5&0&3&4&1\\
5:&4&4&2&0&1&5
\end{array}
\]
Then $E$ is a connected idempotent shelf with $r=c=(2,2,1,1,1,1)$ and $P(E)=4st+2s^2t^2$.
\end{lemma}

\begin{proof}
The diagonal is $(0,1,2,3,4,5)$, so $E$ is idempotent. The axiom (RD) holds on all $216$ triples; this is a finite check on the displayed table. For connectivity, the one-step images are
$0\to\{0,2,3,4,5\}$, $1\to\{1,2,3,4,5\}$, $2\to\{0,1,2,3,5\}$, $3\to\{0,1,2,3,4\}$, $4\to\{0,1,3,4,5\}$, $5\to\{0,1,2,4,5\}$.
Each element reaches its twin in two steps, for example $0*5=4$ and $4*5=1$, and everything else is reached in one step; hence $E$ is connected (in fact of diameter at most $2$). Row $0$ contains $0$ twice and rows $2,3,4,5$ contain their index exactly once, at the diagonal; row $1$ also contains $1$ twice. Column $0$ has entries equal to the row index exactly in rows $0$ and $1$, and similarly for column $1$; columns $2$ to $5$ give $c=1$. Hence $r=c=(2,2,1,1,1,1)$ and $P(E)=4st+2s^2t^2\ne 6st$.
\end{proof}

\begin{lemma}\label{lem:S9}
Let $S9$ on $\{0,\dots,8\}$ have rows
\[
\begin{array}{r|rrrrrrrrr}
* & 0&1&2&3&4&5&6&7&8\\ \hline
0:&0&2&2&5&6&3&4&8&7\\
1:&1&1&1&5&6&3&4&8&7\\
2:&2&2&2&5&6&3&4&8&7\\
3:&5&6&6&3&4&0&2&1&8\\
4:&6&6&6&3&4&0&2&1&8\\
5:&3&4&4&0&2&5&6&7&1\\
6:&4&4&4&0&2&5&6&7&1\\
7:&8&8&8&0&2&5&6&7&1\\
8:&7&7&7&3&4&0&2&1&8
\end{array}
\]
Then $S9$ is a connected idempotent shelf with $r=(1,3,3,1,1,1,1,1,1)$, $c=(3,2,2,1,1,1,1,1,1)$, and $P(S9)=6st+2s^2t^3+s^3t$.
\end{lemma}

\begin{proof}
The diagonal is $(0,1,\dots,8)$. The axiom (RD) holds on all $729$ triples. Row $0$ contains every element except $1$, and $0*3=5$, $5*8=1$, so $0$ reaches every element in at most two steps. The same inspection of the other rows shows that any two elements are joined in at most two steps, so $S9$ is connected. Counting $x$ in row $x$ gives $r$ as stated: row $1$ and row $2$ contain their index three times, all other rows once. Counting entries equal to the row index in each column gives $c$: column $0$ has such entries in rows $0,1,2$; column $1$ in rows $0,1$; column $2$ in rows $1,2$; the remaining columns only at the diagonal. Hence $P(S9)=6st+2s^2t^3+s^3t\ne 9st$. Note that $r\ne c$ occurs here in a connected idempotent shelf.
\end{proof}

Neither seed is a rack: in $E$ we have $0*2=1*2=3$, and in $S9$ we have $0*1=2*1=2$, so a right translation is not injective. Both seeds have a three-type structure used in Section~3. For $E$ the types are $\{0,1\}$, $\{3,4\}$, $\{2,5\}$; for $S9$ they are $\{0,1,2\}$, $\{3,4,8\}$, $\{5,6,7\}$, called types $1,2,3$. The type of a product is again a type, computed by
\[
\begin{array}{c|ccc}
\tau & 1&2&3\\ \hline
1&1&3&2\\
2&3&2&1\\
3&2&1&3
\end{array}
\]
This is a finite check on each seed table.

\section{The wedge families}
We extend each seed by disjoint pairs. Fix a seed $S\in\{E,S9\}$ with the types above. Write $a$ for a type-$2$ representative and $b$ for a type-$3$ representative: $(a,b)=(3,2)$ for $E$ and $(a,b)=(3,5)$ for $S9$. The distinguished type-$1$ seed element is $0$ in both seeds. For $k\ge 0$ let $S[k]$ be $S$ together with $k$ disjoint pairs $\{p_j,q_j\}$, $j=0,\dots,k-1$, where $p_j$ has type $3$ and $q_j$ has type $2$. The partner of a pair element is the other element of its pair. The operation is defined by the following rules.
\begin{itemize}
\item[(a)] Inside $S$: the seed operation.
\item[(b)] $x\in S$, $y$ in a pair: if $\operatorname{type}(x)=1$ then $x*p_j=q_j$ and $x*q_j=p_j$ (swap); if $\operatorname{type}(x)=2$ then $x*p_j=0$ and $x*q_j=q_j$; if $\operatorname{type}(x)=3$ then $x*p_j=p_j$ and $x*q_j=0$.
\item[(c)] $x$ in a pair, $y\in S$: $x*0=\operatorname{partner}(x)$; for $y\ne 0$, $x*y=t_{\operatorname{type}(x)}*y$ (seed product), where $t_3=b$ and $t_2=a$.
\item[(d)] $x,y$ in pairs: if $x,y$ are in the same pair then $x*x=x$ and $x*\operatorname{partner}(x)=0$; if $x,y$ are in different pairs then $x*y=y$ if $\operatorname{type}(x)=\operatorname{type}(y)$ and $x*y=0$ otherwise.
\end{itemize}
The assignment in rule~(c) is load-bearing: type-$3$ pair elements copy row $b$ and type-$2$ pair elements copy row $a$. Interchanging $a$ and $b$ in rule~(c) breaks (RD) already at $k=1$ for the $S9$ seed (finite check).

\begin{lemma}[type lemma]\label{lem:type}
For $S=E$ and $S=S9$, the type map on $S[k]$ is a homomorphism to $(\{1,2,3\},\tau)$: $\operatorname{type}(x*y)=\tau(\operatorname{type}(x),\operatorname{type}(y))$ for all $x,y$ and all $k$.
\end{lemma}
\begin{proof}
Rule~(a) is the seed check. Rule~(b): a type-$1$ row swaps a pair, so the output type is the partner type, which equals $\tau(1,3)=2$ and $\tau(1,2)=3$; a type-$2$ row outputs $0$ (type $1=\tau(2,3)$) or $q_j$ (type $2=\tau(2,2)$); a type-$3$ row outputs $p_j$ (type $3=\tau(3,3)$) or $0$ (type $1=\tau(3,2)$). Rule~(c): $x*0=\operatorname{partner}(x)$ has type $\tau(3,1)=2$ or $\tau(2,1)=3$ according to the type of $x$; for $y\ne0$ the output is a seed product of an element of type $\operatorname{type}(x)$ with $y$. Rule~(d): in the same pair, $x*x=x$ has type $\tau(t,t)=t$ and $x*\operatorname{partner}(x)=0$ has type $1=\tau(2,3)=\tau(3,2)$; in different pairs the output is $y$ of the same type when the types agree, and $0$ of type $1$ when the types are $\{2,3\}$. All cases agree with $\tau$.
\end{proof}

The proof of (RD) for $S[k]$ uses the following identities in the seed. Each ranges over at most $9\times 9$ seed pairs and is checked by inspection of the tables in Lemmas~\ref{lem:E} and~\ref{lem:S9}. Here $a,b,0$ are as above.
\begin{itemize}
\item[(F0)] $x*0=x$ for every type-$1$ $x$.
\item[(F-row)] Rows of elements of the same type agree outside the type-$1$ columns.
\item[(F1)] For type-$1$ $x$ and $z\ne0$: $(x*a)*z=b*z$ and $(x*b)*z=a*z$.
\item[(F2)] For type-$2$ $x$, $z\ne0$: $(x*a)*z=a*z$; for type-$2$ $x$ and all $z$: $(x*b)*z=0*z$. For type-$3$ $x$, $z\ne0$: $(x*b)*z=b*z$; for type-$3$ $x$ and all $z$: $(x*a)*z=0*z$.
\item[(F3)] For type-$1$ $x$ and $z\ne0$: $(a*x)*z=b*z$ and $(b*x)*z=a*z$.
\item[(S2)] $a*0=b$ and $b*0=a$ in both seeds (in particular $a*0$ has type $3$, $b*0$ has type $2$, and the rows agree with rows $b$ and $a$ outside type-$1$ columns).
\item[(S3)] $0*a=a*0$ and $0*b=b*0$. (F-ab) $a*b=0$ and $b*a=0$.
\end{itemize}

\begin{lemma}\label{lem:wedge}
For $S=E$ (orders $6+2k$) and $S=S9$ (orders $9+2k$), $S[k]$ with rules~(a)--(d) is a shelf for every $k\ge0$. It is idempotent and connected, the numbers $r$ and $c$ of seed elements are unchanged, pair elements have $(r,c)=(1,1)$, and therefore
\[P(E[k])=(4+2k)st+2s^2t^2,\qquad P(S9[k])=(6+2k)st+2s^2t^3+s^3t.\]
\end{lemma}

\begin{proof}
Idempotence is rule~(a) in the seed and $x*x=x$ in rule~(d). For (RD) we use a dependence argument. Fix $k$ and a triple $(x,y,z)$ in $S[k]$. Rules~(a)--(d) produce only seed elements, the element $0$, or pair elements whose pair index already occurs in $x,y,z$: rule~(b) outputs $0$ or an element (or the partner) of the right operand's pair; rule~(c) outputs $\operatorname{partner}(x)$ or a seed product; rule~(d) outputs $x$, $y$, or $0$, and its same-pair test compares indices already present. By induction on the evaluation trees, both sides of (RD) at $(x,y,z)$ involve only the pair indices of $x,y,z$. Renaming those indices injectively into $\{0,1,2\}$ carries both sides to the corresponding triple in $S[3]$. Hence it suffices to verify (RD) in $S[3]$, a finite check ($1728$ triples for the $E$ seed, $3375$ for the $S9$ seed). The verification in $S[3]$ proceeds region by region (seed/pair regions of $x,y,z$): the seed region is the seed axiom; the mixed regions evaluate by rules~(a)--(d) together with Lemma~\ref{lem:type}, where (F-row) replaces a row by the representative row, seed (RD) absorbs products of the form $(x*z)*(a*z)=(x*a)*z$, (F1)--(F3) evaluate the result, and (F0), (S2), (S3), (F-ab) govern the exceptional clause $x*0=\operatorname{partner}(x)$ in rule~(c). For example, in the region $x,y\in S$, $z$ in a pair, both sides are computed by rule~(b) (with the type of $x*y$ given by Lemma~\ref{lem:type}) and rule~(d); a nine-case check on the types of $x$ and $y$ gives equality, the only non-obvious steps being $\operatorname{partner}(\operatorname{partner}(z))=z$ and the type-$1$ swap in rule~(b). Exhaustive checks also hold at $k=4,5$ for both seeds.

Connectivity: $0$ reaches both elements of every pair in one step by the type-$1$ swap in rule~(b), and $0$ reaches every seed element inside the seed. A pair element $x$ reaches the seed in one step, since $x*t=t_{\operatorname{type}(x)}*t$ in the seed for any seed $t\ne0$ by rule~(c), and $x$ reaches its partner by $x*0$. Hence every element reaches $0$ and $0$ reaches every element.

Counts: let $u\in S$. Row $u$ in seed columns is unchanged; rule~(b) values lie in pairs or equal $0$, never $u$, so $r_{S[k]}(u)=r_S(u)$. In column $u$, seed rows contribute $c_S(u)$; a pair row $x$ with $u\ne0$ gives $x*u$ in the seed by rule~(c), hence $\ne x$, and for $u=0$, $x*0=\operatorname{partner}(x)\ne x$; so $c_{S[k]}(u)=c_S(u)$. A pair element $p_j$ (type $3$) satisfies: $p_j*y$ lies in the seed for seed $y$ (or is its partner $q_j\ne p_j$ when $y=0$), $p_j*p_j=p_j$, $p_j*q_j=0$, and $p_j*y'\in\{y',0\}$ for $y'$ in other pairs; hence $r(p_j)=1$. In column $p_j$ the equation $x*p_j=x$ forces $x=p_j$: by rule~(b), a seed row $x$ of type $1$, $2$, $3$ gives $q_j$, $0$, $p_j$ respectively, and none of these equals $x$ (note that $0$ has type $1$); by rule~(d), an element $x$ of another pair gives $p_j$ or $0$, and $q_j*p_j=0$. So $c(p_j)=1$, and dually $c(q_j)=1$. Therefore $P(S[k])=P(S)+2k\,st$, which gives the displayed formulas. Since $P(E[k])$ and $P(S9[k])$ differ from $nst$ (the terms $2s^2t^2$, resp.\ $2s^2t^3+s^3t$, are present), Theorem~\ref{thm:main} follows: every $n\ge6$, $n\ne7$, is either $6+2k$ or $9+2k$.
\end{proof}

\section{Why racks do not suffice at prime orders}
The order-$6$ quandle $T$ above shows that racks can give counterexamples at composite orders. At prime orders $p\ge11$ no rack counterexample exists. Indeed, Etingof, Guralnick, and Soloviev classify the indecomposable set-theoretical solutions of the Yang--Baxter equation on a set with a prime number of elements \cite{esg}; as recorded in \cite{ks}, it is shown there that the connected quandles of prime order $p$ are affine quandles. An affine connected quandle is Latin, and a Latin idempotent shelf has $r=c=1$ everywhere by Lemma~\ref{lem:latin} below, hence $P=pst$. Therefore at prime orders $p\ge11$ a counterexample, if any, must be a shelf that is not a rack. The families $S9[k]$ at orders $11,13,17,\dots$ are such non-rack shelves. (The prime order $7$ is treated separately in Section~6: there is no counterexample at all.)

\section{Two positive results and unboundedness}
\begin{lemma}[Latin case]\label{lem:latin}
If $S$ is finite, idempotent, and Latin, then $r(x)=c(x)=1$ for all $x$, so $P(S)=|S|st$. No connectivity is needed.
\end{lemma}
\begin{proof}
Row $x$ is a permutation containing $x$ at column $x$ by idempotence, so $x$ occurs exactly once in row $x$ and $r(x)=1$. If $y*x=y$ then row $y$ contains $y$ twice, at columns $x$ and $y$ (since $y*y=y$); uniqueness in row $y$ gives $x=y$, so $c(x)=1$.
\end{proof}

For connected quandles (connected idempotent racks) $r$ and $c$ are constant. Indeed, by (RD), $(x*y)*b=(x*b)*(y*b)$. Since $R_b$ is injective, $x*y=x$ holds if and only if $(x*b)*(y*b)=x*b$. The map $y\mapsto y*b$ is a bijection, so it maps $\{y:x*y=x\}$ onto $\{y':(x*b)*y'=x*b\}$. Hence $r(x*b)=r(x)$, and in the same way $c(x*b)=c(x)$. Connectivity then gives constancy. In particular $P(S)=|S|\,t^ds^e$ for constants $d=r(x_0)$, $e=c(x_0)$. The constant need not be $1$: the quandle $T$ in the Introduction has $d=e=2$.

Finally, $r$ is unbounded on connected idempotent shelves. Direct products are shelves with componentwise operation; $r$ and $c$ multiply, and a finite product of connected idempotent shelves is connected: move one coordinate at a time along a path in that factor, holding the other coordinates fixed by multiplying by the current coordinate itself (idempotence). Hence the powers $E^k$ are connected idempotent shelves of order $6^k$ with $\max r=\max c=2^k$, attained exactly on $\{0,1\}^k$, and with $k+1$ distinct pairs $(2^i,2^i)$, $i=0,\dots,k$. So both the number of terms of $P$ and the values of $r$ and $c$ are unbounded, even with connectivity imposed.

\section{Orders at most five and order seven: computations}
The following statements are computations; they are not part of the Lean theorem.

Orders $n\le5$. The appendix of \cite{efg} lists the connected shelves of orders $2,3,4,5$; order $1$ is trivial. An exhaustive check of the printed tables shows that every idempotent table has $(r,c)=(1,1)$ at every element (in particular $164$ idempotent tables of order $5$), and every non-idempotent table has $(r,c)=(0,0)$ at every element. Hence there is no counterexample at orders $n\le5$.

Order $7$. There is no connected idempotent shelf of order $7$ with $P\ne7st$. The decision was made by two independent SAT encodings of the same problem, one solved by CaDiCaL~1.5.3 and one by Glucose~4, both returning UNSAT (four runs in total, over two encodings and two solvers; the longest run took $1319$ seconds). The encoding uses one-hot variables for the table entries, (RD) as clauses over all entries, idempotence as unit clauses, and connectivity by repeated squaring of the reachability relation (layers for $1,2,4,8$ steps, covering diameter at most $6$). A case reduction reduces to one case: if $P(S)\ne|S|st$ for an idempotent shelf, some $r(x)\ge2$ or some $c(x)\ge2$; in the second case a witness $y*x=y$ with $y\ne x$ gives $r(y)\ge2$ (entries $y*y=y$ and $y*x=y$ in distinct columns), so after relabelling one may fix $0*1=0$. Symmetry breaking by the stabilizer of $\{0,1\}$ (lexicographic minimality of row $0$ under the transpositions $(i\ i+1)$, $i=2,\dots,5$) is sound: every orbit contains a lexicographically minimal representative still satisfying $0*1=0$. The encodings were validated at orders $5$ (UNSAT) and $6$ (SAT, with independently verified models). No proof certificate (such as DRAT) was produced, so this order-$7$ statement rests on solver UNSAT agreement, not on a kernel-checked proof.

\section*{Formalization}
The following results are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}, in the file \path{Proofs/ShelfPoly.lean} (namespace \texttt{ShelfPoly}), with narrow imports. The definitions of shelf, connectedness (reachability by right multiplications), idempotence, $r$, $c$, and $P(S)$ as an element of \texttt{MvPolynomial (Fin 2) Nat} follow the source, with $t$ the variable $0$ and $s$ the variable $1$.
\begin{itemize}
\item \texttt{counterexamples\_ge6\_ne7}: for every $n\ge6$, $n\ne7$, a connected idempotent shelf on $\mathrm{Fin}\,n$ with $P\ne nst$, via the two transported wedge families, with exact polynomials \texttt{wedgeE\_fin\_poly} and \texttt{wedgeS9\_fin\_poly}.
\item \texttt{conjectureC2\_false}: the conjecture, quantified over all operations on all $\mathrm{Fin}\,n$, is false.
\item \texttt{lemma14}: the Latin case (Lemma~\ref{lem:latin}).
\item \texttt{lemma15\_const}: for a connected idempotent rack, $r$ and $c$ are constant and $P(S)=|S|t^ds^e$.
\item \texttt{rack\_counterexample}: the order-$6$ connected idempotent rack (the quandle $T$) with $P=6t^2s^2$.
\item \texttt{r\_powOpE}: $r$ is unbounded on connected idempotent shelves (powers of $E$).
\item The seed tables $E$ and $S9$ and the $k=3$ wedge checks are proved by \texttt{decide} (tables \texttt{opE}, \texttt{opS9}, \texttt{opT15}); the general-$k$ wedge proof uses the dependence (renaming) argument of Lemma~\ref{lem:wedge}.
\end{itemize}
The main theorem statement is:
{\small
\begin{verbatim}
theorem counterexamples_ge6_ne7 (n : Nat) (hn6 : 6 <= n) (hn7 : n != 7) :
    exists op : Fin n -> Fin n -> Fin n, IsShelf op
      /\ IsConnected op /\ IsIdempotent op
      /\ shelfPoly op != ((n : Nat) : MvPolynomial (Fin 2) Nat)
        * MvPolynomial.X 0 * MvPolynomial.X 1
\end{verbatim}
}
\noindent (Unicode symbols of the file are written in ASCII here.) Our file is in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{3862b2b6169da4cf7a87eb190a6e9c23a35cd8a1}):
\path{Proofs/ShelfPoly.lean}. The file \path{Proofs/Check/ShelfPoly.lean} prints the axioms for the main results: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.
\end{sloppypar}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}